\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Poi}{Poi}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\re}{Re}

\title{Stability of a Discrete-Time Hawkes Process\\ with Inhibition and Memory Three}
\hypersetup{pdftitle={Stability of a Discrete-Time Hawkes Process with Inhibition and Memory Three},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $X_n$ be a Poisson variable with mean $(aX_{n-1}+bX_{n-2}+cX_{n-3}+\lambda)_+$ given the past, where $a,b,c$ are real and $\lambda>0$. This is a discrete-time Hawkes process with memory three, and negative coefficients model inhibition. Let $P(x)=x^3-ax^2-bx-c$.
\begin{itemize}[leftmargin=1.5em]
\item For $c<0$ the chain is geometrically ergodic if $b<1$ and $P$ has no real root in $[1,\infty)$, and transient if $b>1$ or if $P$ has a root larger than $1$.
\item If $c<0$, $b=1$ and $P$ has no real root in $[1,\infty)$, the chain is null recurrent for $\lambda\le\frac12$ and transient for $\lambda>\frac12$.
\item A conjecture from the literature states that the chain is ergodic if $b\le1$, $c<0$ and the discriminant of $P$ is negative. It follows that this holds for all $b<1$ and does not extend to $b=1$.
\item For $c>0$ we give regions in which the chain is geometrically ergodic although $c$ is arbitrarily large, with a sharp threshold $ac=1$ in one of them.
\item For every finite memory the chain is geometrically ergodic if all orbits of the associated deterministic map tend to $0$.
\end{itemize}
\end{abstract}

\section{Introduction}

Hawkes processes model events that make later events more or less likely, for example the spikes of a neuron. We study the discrete-time version of~\cite{C2,C1} with memory three. Let $a,b,c\in\R$ and $\lambda>0$, and let $x_+=\max(x,0)$. Given the past, $X_n$ is a Poisson variable with mean
\[
(aX_{n-1}+bX_{n-2}+cX_{n-3}+\lambda)_+ .
\]
Positive coefficients model excitation and negative ones inhibition. The state is the triple of the last three counts, \emph{newest first}, and $0=(0,0,0)$. From every state three zeros in a row have positive probability, so $0$ is an accessible atom of the Markov chain on $\N^3$. The chain is aperiodic, since it stays in $0$ with probability $e^{-\lambda}$.

Let $\tau_0$ be the first return time to $0$. The chain is \emph{ergodic} if there is a stationary law and the chain started at $0$ converges to it, which holds if and only if $\E_0\tau_0<\infty$. It is \emph{geometrically ergodic} if the chain converges to the stationary law exponentially fast from every state. It is \emph{transient} if $\Pb_0(\tau_0=\infty)>0$, and \emph{null recurrent} if $\tau_0<\infty$ almost surely from every state and $\E_0\tau_0=\infty$.

For coefficients of mixed signs the long-term behaviour is subtle. For memory two it is known except on a boundary curve~\cite{C2}. For memory three, sufficient conditions are given in~\cite{C1}, together with the following conjecture. Let
\[
P(x)=x^3-ax^2-bx-c,\qquad\Disc(P)=a^2b^2+4b^3-4a^3c-18abc-27c^2 .
\]
Conjecture~2.5 of~\cite{C1} states that the chain is ergodic if $b\le1$, $c<0$ and $\Disc(P)<0$.

\begin{theorem}\label{neg}
Let $c<0$ and $\lambda>0$.
\begin{enumerate}[(i)]
\item If $b<1$ and $P$ has no real root in $[1,\infty)$, the chain is geometrically ergodic.
\item If $b>1$, or if $P$ has a real root larger than $1$, the chain is transient.
\item If $b=1$ and $P$ has no real root in $[1,\infty)$, the chain is transient for $\lambda>\frac12$ and null recurrent for $\lambda\le\frac12$.
\end{enumerate}
\end{theorem}

The only case with $c<0$ that is not covered is $b\le1$ with largest real root of $P$ equal to $1$.

\begin{corollary}\label{conj}
Let $c<0$ and $\Disc(P)<0$. The chain is geometrically ergodic for $b<1$, null recurrent for $b=1$ and $\lambda\le\frac12$, and transient if $b>1$, or if $b=1$ and $\lambda>\frac12$.
\end{corollary}
\begin{proof}
$P$ has exactly one real root, and $P(0)=-c>0$, so this root is negative.
\end{proof}

So Conjecture~2.5 of~\cite{C1} holds for all $b<1$, and at $b=1$ the chain is not ergodic for any $\lambda>0$. Ergodicity was known before for $b<0$ \cite[Theorem~2.2]{C1} and for $0\le b<1$ with $a_++b<1$ \cite[Theorem~2.1]{C1}.

\begin{theorem}\label{pos}
Let $c>0$.
\begin{enumerate}[(i)]
\item If $a<0<b<1$ and $ab+c\le0$, the chain is geometrically ergodic.
\item If $a>0$, $a^2+b\le0$, $ab+c\le0$ and $ac<1$, the chain is geometrically ergodic.
\item If $a>0$, $a^2+b<0$, $ab+c<0$ and $ac>1$, the chain is transient.
\end{enumerate}
\end{theorem}

In (i) the coefficient $c$ can be arbitrarily large, and in (ii) $a$ or $c$ can be. In contrast, for $a,b<0$ every $c>1$ gives a transient chain~\cite{C1}. So a small excitation at lag one, together with a strong inhibition at lag two, can stabilize a chain with $c>1$.

The ergodic cases use a criterion that holds for every memory $p$. Let the coefficients be $a_1,\dots,a_p$, and let
\[
F(x_1,\dots,x_p)=\bigl((a_1x_1+\dots+a_px_p)_+,x_1,\dots,x_{p-1}\bigr)\qquad\text{on }\R_+^p .
\]
We call $F$ the \emph{fluid map}. It is continuous, Lipschitz and homogeneous of degree $1$.

\begin{theorem}\label{fluid}
If $F^n(x)\to0$ for every $x\in\R_+^p$, then the chain with memory $p$ is geometrically ergodic for every $\lambda>0$.
\end{theorem}

\paragraph{Why $b=1$ is critical.} Let $b=1$ and $c<0$, and let $P$ have no real root in $[1,\infty)$. Then $a+c<0$. From a state $(0,z,0)$ with large $z$ the next count is about $z$. For the count after it, the expression inside the positive part is about $(a+c)z<0$, so that count is exactly $0$. As long as the counts stay large, every second count is $0$, and the others follow $z\mapsto\Poi(z+\lambda)$. This is a critical branching process with $\Poi(1)$ offspring and $\Poi(\lambda)$ immigration, which is recurrent exactly for $\lambda\le\frac12$ and never has a stationary law.

\paragraph{Scope and related work.} The model and the conjecture are from~\cite{C1}; all statements about~\cite{C1} refer to version~1 of the arXiv paper. The case of memory two was treated in~\cite{C2}. Theorem~\ref{neg}(ii) for $b>1$ and $ab+c<0$ is contained in~\cite[Proposition~2.4]{C1}. For $c>0$ with $a$ and $b$ of opposite sign, Theorem~\ref{pos} covers only a part of the parameters. Counts are Poisson, and $\lambda>0$ stands inside the positive part. To our knowledge the results are new, except for the cases named here.

\paragraph{Notation.} Let $l(x)=ax_1+bx_2+cx_3$ and $|x|=|x_1|+|x_2|+|x_3|$. If $z_1,z_2,z_3$ are the roots of $P$, then $a=z_1+z_2+z_3$, $-b=z_1z_2+z_1z_3+z_2z_3$ and $c=z_1z_2z_3$, so
\begin{equation}\label{id}
ab+c=-(z_1+z_2)(z_1+z_3)(z_2+z_3).
\end{equation}
An argument $l(X)+\lambda$ that is negative gives a count that is exactly $0$; we then say that the orbit is \emph{truncated}. For the fluid map the word is used in the same way with $\lambda=0$. Poisson tails are used in the form $\Pb(|\Poi(m)-m|\ge t)\le2\exp(-t^2/(2(m+t)))$.

\section{The fluid criterion: proof of Theorem~\ref{fluid}}

\emph{Uniform decay.} For each $x$ with $|x|=1$ there is $n(x)$ with $|F^{n(x)}(x)|<\frac14$. By continuity and compactness finitely many values of $n(x)$ suffice. By homogeneity and $|F(x)|\le C|x|$ there is one $\theta\in\N$ with $|F^\theta(x)|\le|x|/2$ for all $x$.

\emph{Noise.} Write $\mathbf X_n$ for the state at time $n$. If $\mathbf X_n=x$, then the first coordinate of $\mathbf X_{n+1}-F(x)$ has absolute value at most $|\Poi(s)-s|+\lambda$ with $s\le C|x|+\lambda$, and the others are $0$. So its mean is at most $\lambda+\sqrt{C|x|+\lambda}$. Since $F$ is Lipschitz and $\E|\mathbf X_j|\le C'(|x|+1)$ for $j\le\theta$, induction gives $\E_x|\mathbf X_\theta-F^\theta(x)|\le C''(\sqrt{|x|}+1)$, and so $\E_x|\mathbf X_\theta|\le\frac34|x|+C'''$.

\emph{One-step drift.} Let $q=(3/4)^{1/\theta}$ and
\[
V(x)=1+\sum_{j=0}^{\theta-1}q^{-j}\,\E_x|\mathbf X_j| .
\]
Let $\mathcal P$ be the transition operator of the chain. Then
\[
\mathcal PV(x)=1+q\bigl(V(x)-1-|x|+q^{-\theta}\E_x|\mathbf X_\theta|\bigr)\le qV(x)+\mathrm{const},
\]
and $V(x)\ge|x|$ is large outside finite sets. Finite sets are small, since $0$ is reached in $p$ steps with probability bounded below. The geometric drift theorem~\cite{MT} gives the claim.\qed

\section{Fluid orbits: proof of Theorem~\ref{neg}(i) and Theorem~\ref{pos}(i),(ii)}

By Theorem~\ref{fluid} it is enough to show that all fluid orbits tend to $0$. We write such an orbit as a sequence $(x_n)$ with $x_{n+1}=(ax_n+bx_{n-1}+cx_{n-2})_+$.

\begin{lemma}\label{A}
Let $c\ne0$ and let all positive roots of $P$ be smaller than $1$. If $ax_n+bx_{n-1}+cx_{n-2}\ge0$ for all $n$ from some time on, then $x_n\to0$.
\end{lemma}
\begin{proof}
From that time on $(x_n)$ is a nonnegative solution of the linear recursion. If it is not eventually $0$, then $\sum x_nz^n$ is a rational function with infinitely many nonzero coefficients, so it is not a polynomial. By Pringsheim's theorem its radius of convergence is a singularity, so the inverse of the radius is a positive root of $P$, hence smaller than $1$.
\end{proof}

\begin{lemma}\label{B}
Let $0\le r_1\le s\le r_2<1$ with $s>0$, and let $P$ have the roots $r_1,r_2,-s$. Let $(u_n)$ solve the linear recursion with $u_0=0$, $u_{-1}=1$, $u_{-2}=0$, and let $(g_n)$ solve it with $g_0=1$, $g_{-1}=g_{-2}=0$. Then $\sup_{n\ge1}u_n<1$, and $g_n\ge0$ for all $n$.
\end{lemma}
\begin{proof}
We have $\sum g_nz^n=1/((1-r_1z)(1-r_2z)(1+sz))$, and $1/((1-r_2z)(1+sz))$ has the coefficients $(r_2^{n+1}-(-s)^{n+1})/(r_2+s)\ge0$. So $g_n\ge0$.

Put $e_n=u_n-r_1u_{n-1}$. This sequence solves the recursion with roots $r_2,-s$, with $e_0=-r_1$ and $e_1=b=s(r_1+r_2)-r_1r_2$. So $e_n=\alpha r_2^n-(r_1+\alpha)(-s)^n$ with
\[
0\le\alpha=\frac{r_2(s-r_1)}{r_2+s}\le\frac{s-r_1}{1+s},
\]
since $r_2\le1$. For $n\ge1$ we have $u_n=r_1^2u_{n-2}+(e_n+r_1e_{n-1})$ and
\begin{align*}
e_n+r_1e_{n-1}&=\alpha r_2^{n-1}(r_1+r_2)+(r_1+\alpha)(-s)^{n-1}(s-r_1)\\
&\le\alpha(1+r_1)+(r_1+\alpha)(s-r_1)=\alpha(1+s)+r_1(s-r_1)\le(s-r_1)(1+r_1)=:\kappa .
\end{align*}
Since $s<1$, $\kappa<(1-r_1)(1+r_1)=1-r_1^2$. With $u_0=0$ and $u_{-1}=1$, induction gives $u_n\le r_1^2+\kappa<1$ for all $n\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{neg}(i)]
Let $c<0$, $b<1$, and let $P$ have no root in $[1,\infty)$. By Lemma~\ref{A} an orbit that is truncated only finitely often tends to $0$. After a truncation the state is $(0,x,y)$ with $x,y\ge0$.

\emph{Case $b\le0$.} The next value is $(bx+cy)_+=0$ and the one after it is $(cx)_+=0$. The orbit is $0$ from then on.

\emph{Case $0<b<1$ and $ab+c\le0$.} The next value is $u=(bx+cy)_+\le bx$. If $u=0$, the following value is $(cx)_+=0$ and the orbit is $0$. If $u>0$, the value after it is $(au+cx)_+=0$: this is clear for $a\le0$, and for $a>0$ we have $au+cx\le(ab+c)x\le0$. The state is now $(0,u,0)$. By the same argument it is $(0,bu,0)$ two steps later, then $(0,b^2u,0)$, and so on.

\emph{Case $0<b<1$ and $ab+c>0$.} Since $P(0)=-c>0$, $P$ has a negative root $-s$. Suppose the other roots are $z,\bar z$, not real. Then $b=2s\re z-|z|^2>0$ gives $\re z>0$, and~\eqref{id} gives $ab+c=-2\re z\,|z-s|^2\le0$, a contradiction. If the other roots are negative, then $b<0$, a contradiction. They have the same sign, since $c<0$. So they satisfy $0<r_1\le r_2<1$, and~\eqref{id} reads $ab+c=-(r_1+r_2)(s-r_1)(s-r_2)>0$. So $r_1<s<r_2$, and Lemma~\ref{B} applies. Let $\rho=\sup_{n\ge1}u_n<1$; we may increase it so that $\rho>0$. From $(0,x,y)$ up to the next truncation the orbit is $x_n=xu_n+cy\,g_{n-1}\le\rho x$. So the value just before the next zero is at most $\rho x$. If the first value is $0$, the orbit is $0$ from then on. After $k$ truncations all values are at most $\rho^{k-1}x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pos}(i)]
Here $c\le-ab$ gives $P(1)=1-a-b-c\ge(1-a)(1-b)>0$. By the rule of signs $P$ has exactly one positive root, and it is smaller than $1$. Lemma~\ref{A} covers orbits that are truncated only finitely often. After a truncation the state is $(0,x,y)$, the next value is $u=bx+cy\ge0$, and then $au+cx=(ab+c)x+acy\le0$. So the state is $(0,u,0)$. From there it is $(0,bu,0)$ two steps later, and so on.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pos}(ii)]
Here $b<0$. We use two facts.
\begin{enumerate}[({F}1)]
\item If $x_{n+1}>0$, then
\[
x_{n+2}=\bigl((a^2+b)x_n+(ab+c)x_{n-1}+ac\,x_{n-2}\bigr)_+\le ac\,x_{n-2} .
\]
\item From $(x,0,0)$ the next values are $ax$, $0$, $0$, $acx$, because $(a^2+b)x\le0$ and $(ab+c)x\le0$. So the state after four steps is $(acx,0,0)$.
\end{enumerate}
An orbit without a zero after some time tends to $0$ by (F1), since $ac<1$. An orbit with two zeros in a row has a state $(0,0,y)$, then $(cy,0,0)$, and tends to $0$ by (F2). There remain the orbits with infinitely many zeros that are all isolated. Take a block $z_1,\dots,z_k>0$ between two zeros, and let $p\ge0$, $q>0$ be the two values before the first of these zeros. Then $z_1=cp+bq$.

\emph{$k=1$ is impossible.} The state $(0,z_1,0)$ gives $(bz_1)_+=0$, a second zero.

\emph{$k=2$ is impossible.} We have $z_2=az_1+cq=(ab+c)q+acp$, and the value after the zero is the positive part of
\[
cz_1+bz_2=c(ab+c)p+b(ab+2c)q .
\]
If $ab+2c\ge0$, both terms are at most $0$. If $ab+2c<0$, then $p>-bq/c$, which follows from $z_1>0$, and $ab+c\le0$ show that the sum is at most $-b(ab+c)q+b(ab+2c)q=bcq<0$. In both cases there is a second zero.

\emph{$k\ge4$ is impossible.} By (F1), $z_4$ is at most $ac$ times the zero before $z_1$.

So $k=3$ for every block. For consecutive blocks $z$ and $z'$ we have $z_1'=cz_2+bz_3\le cz_2$ and $z_2'=(ab+c)z_3+acz_2\le acz_2$, and $z_3'\le acz_3$ by (F1). So $z_2$ and $z_3$ decay geometrically, and then $z_1$ does as well.
\end{proof}

\section{The boundary \texorpdfstring{$b=1$}{b = 1}: proof of Theorem~\ref{neg}(iii)}

Let $c<0$ and $b=1$, and let $P$ have no root in $[1,\infty)$. Then $a+c=ab+c<0$. Indeed, $P$ has a negative root $-s$. If $P$ has no positive root, the other roots are not real, since negative ones give $b<0$; then $\re z>0$ and $ab+c=-2\re z\,|z-s|^2\le 0$ as in Section~3, and $z\ne s$ since $z$ is not real, so $ab+c<0$. Otherwise $0<r_1\le r_2<1$, and $1=b=s(r_1+r_2)-r_1r_2$ gives $s=(1+r_1r_2)/(r_1+r_2)>1>r_2$, because $(1-r_1)(1-r_2)>0$. Then~\eqref{id} gives $ab+c<0$.

\paragraph{Two-step cycles.} From $(0,z,0)$ the next value is $Y\sim\Poi(z+\lambda)$. If $aY+cz+\lambda\le0$, the value after it is $0$ and the state is $(0,Y,0)$. Fix $\vartheta>1$ with $a\vartheta+c<0$. There is $z_1$ such that for $z\ge z_1$ the cycle is kept whenever $Y\le\vartheta z$. As long as it is kept, the nonzero values satisfy $Z_{k+1}\sim\Poi(Z_k+\lambda)$. Call $Y>\vartheta z$ a \emph{bad exit}. For large $z$ both $\Pb(\text{bad exit})$ and $\E[Y;\text{bad exit}]$ are at most $e^{-\kappa z}$ for some $\kappa>0$. Take $z_0\ge z_1$ large. Let $\sigma$ be the first $k$ with $Z_k<z_0$ or with a bad exit in step $k$; in the second case let $Z_k$ be the value $Y$ of the bad exit. The state $0$ is not visited before $\sigma$. Every $(0,z,0)$ with $z\geq 1$ can be reached from $0$ without a return to $0$: draw $z$, then $0$.

\subsection{Never ergodic}
Suppose $\E_0\tau_0<\infty$. Then $\E\sigma<\infty$ from $(0,z,0)$ for every $z$. Take $z>z_0$. Let $g$ be smooth, concave and non-decreasing on $[0,\infty)$ with $g(u)=u$ on $[0,1]$ and constant for $u\ge2$, and let $f_N(x)=Ng(x/N)$. Then $|\E f_N(\Poi(x+\lambda))-f_N(x)|\le C$ uniformly in $x$ and $N\ge1$: for $x\le4N$ by Taylor's formula, and for $x>4N$ because $f_N(x)$ is the maximum of $f_N$ and the difference is at most $2N\,\Pb(\Poi(x+\lambda)<2N)$. For fixed $x$ the difference tends to $\lambda$ as $N\to\infty$. Dynkin's formula and dominated convergence, with the dominating variable $C\sigma$, give
\[
\lim_{N\to\infty}\E f_N(Z_\sigma)=z+\lambda\,\E\sigma .
\]
Since $f_N(x)\le x$, the left side is at most
\[
\E Z_\sigma\le z_0+\E\sum_{k<\sigma}e^{-\kappa Z_k}\le z_0+e^{-\kappa z_0}\E\sigma .
\]
For $e^{-\kappa z_0}<\lambda$ and $z>z_0$ this is a contradiction. So the chain is not ergodic, for any $\lambda>0$.

\subsection{Transient for \texorpdfstring{$\lambda>\frac12$}{lambda > 1/2}}
Let $0<\delta<2\lambda-1$ and $h(x)=x^{-\delta}$. For large $x$ and $y=\Poi(x+\lambda)$,
\[
\E[h(y);y\ge x/2]-h(x)=-\delta x^{-\delta-1}\Bigl(\lambda-\frac{1+\delta}2+o(1)\Bigr)\le-c'x^{-\delta-1}
\]
with some $c'>0$, and $\Pb(y<x/2)+\Pb(\text{bad exit})\le Ce^{-\kappa x}$. Let $M_k=h(Z_k)/h(z_0)$ for $k<\sigma$ and $M_k=1$ for $k\ge\sigma$. For $y<z_0$ we have $1\le h(y)/h(z_0)$. So for $x\ge z_0$ the expected value after one step is at most
\[
\frac{h(x)-c'x^{-\delta-1}}{h(z_0)}+Ce^{-\kappa x},
\]
which is at most $h(x)/h(z_0)$ if $z_0$ is large. So $M$ is a supermartingale, and $\Pb_z(\sigma<\infty)\le(z/z_0)^{-\delta}<1$ for $z>z_0$. On $\{\sigma=\infty\}$ the chain never visits $0$. So it is transient.

\subsection{Recurrent for \texorpdfstring{$\lambda\le\frac12$}{lambda <= 1/2}}
Let $K=\{(0,z,0):z\ge0\}$ and $W(x)=\log(1+|x|)$. Constants do not depend on the state.

\begin{lemma}\label{hit}
From every state $x$ the set $K$ is reached almost surely, and the expected value of $W$ at the hitting time is at most $C(1+W(x))$.
\end{lemma}
\begin{proof}
Let $Ax=(l(x),x_1,x_2)$ for $x\in\R^3$, without a positive part, and let $|l(x)|\le M|x|$. The set
\[
\mathcal N=\{x\ge0,\ |x|=1,\ l(A^nx)\ge0\text{ for all }n\ge0\}
\]
is compact. If it is empty, the event $B$ below has probability close to $1$ for large $|x|$, and the argument is the same. By Lemma~\ref{A}, $A^nx\to0$ for $x\in\mathcal N$, hence on the linear span of $\mathcal N$, and there uniformly on bounded sets. Take $J_1$ with $|A^{J_1}x|\le\frac14$ on $\mathcal N$. The compact sets $\mathcal N_{J,d}=\{x\ge0,|x|=1,l(A^nx)\ge-d\text{ for }n\le J\}$ decrease to $\mathcal N$ as $J\to\infty$ and $d\to0$. So there are $J\ge J_1$ and $d>0$ with $|A^{J_1}x|\le\frac12$ on $\mathcal N_{J,d}$. Take $0<\eta\le\frac16$ with $M\eta\le d/2$.

Let $B$ be the event that $l(\mathbf X_n)+\lambda<0$ for some $n\le J$. Off $B$ the first coordinate of $\mathbf X_{n+1}-A\mathbf X_n$ is $\Poi(m)-m+\lambda$ with $m=l(\mathbf X_n)+\lambda$. So off $B$ and off an event $G$ with $\Pb_x(G)\to0$ as $|x|\to\infty$ we have $|\mathbf X_n-A^nx|\le\eta|x|$ for all $n\le J$. Then $l(A^nx)\ge-\lambda-M\eta|x|\ge-d|x|$ for large $|x|$, so $x/|x|\in\mathcal N_{J,d}$ and $|\mathbf X_{J_1}|\le(\frac12+\eta)|x|\le\frac23|x|$.

On $B$ the next state, after the first such $n$, is $(0,u,v)$. From there $K$ is reached in at most two more steps with probability at least some $p_0>0$. Indeed, for $u\ge u_0$ the next value $Y$ has mean at most $u+\lambda$, and $aY+cu+\lambda<0$ with probability close to $1$, so the state is $(0,Y,0)$. For $u<u_0$ the next value is $0$ with probability at least $e^{-u_0-\lambda}$, and the value after it is $0$ with probability at least $e^{-\lambda}$.

The positive part of the largest increment of $W$ within $J+3$ steps has a second moment of at most some $C_2^2$, since $\E[(1+|\mathbf X_{n+1}|)^2\mid\mathbf X_n=x]\le C(1+|x|)^2$. Choose $\eps\in(0,0.01]$ with $C_2\sqrt{2\eps}\le0.1$, and let $R$ be large.

\emph{States with $|x|\ge R$ and $\Pb_x(B)<\eps$.} Use a block of $J_1$ steps. Then
\[
\E_xW(\mathbf X_{J_1})-W(x)\le-(1-2\eps)\bigl(\log\tfrac32-0.01\bigr)+C_2\sqrt{2\eps}\le-\tfrac14 .
\]

\emph{States with $|x|\ge R$ and $\Pb_x(B)\ge\eps$.} Use a block of $J+3$ steps. The set $K$ is hit in it with probability at least $p_1=\eps p_0$. By the inequalities of Cauchy-Schwarz and Minkowski the expected value of $W$ at the end, on the event that $K$ is not hit, is at most $\sqrt{1-p_1}\,(W(x)+C_2)\le W(x)-\frac14$.

\emph{States with $|x|<R$.} Use blocks of three steps. The state $0\in K$ is reached with probability at least some $p_2>0$, and the expected value of $W$ after the block is at most $C$.

Let $\widetilde W=W+C_3$ as long as $K$ is not hit, and $\widetilde W=0$ afterwards, with $p_2C_3\ge C+\frac14$. Then $\widetilde W$ has drift at most $-\frac14$ per block from every state. So the number $T$ of blocks until $K$ is hit satisfies $\E_xT\le4(W(x)+C_3)$. In each block the expected value of the maximum of $W$ minus its value at the start is at most $C$. So the expected value of $W$ at the hitting time is at most $W(x)+C\,\E_xT$.
\end{proof}

Watch the chain at $K$. From $(0,z,0)$ let $(0,Z',0)$ be the state after two steps if the cycle is kept, and the next hit of $K$ after the exit otherwise. Let $f(z)=\log\log(z+e^2)$. For $y=\Poi(z+\lambda)$, Taylor's formula to order three and $\E|y-z|^3=O(z^{3/2})$ give
\[
\E f(y)-f(z)=\frac{\lambda-\frac12}{z\log z}-\frac1{2z(\log z)^2}+O(z^{-3/2}),
\]
which is negative for large $z$, and at most $-1/(3z(\log z)^2)$, if $\lambda\le\frac12$. The bad exits change this by at most $Ce^{-\kappa z}(1+\log z)$, by Lemma~\ref{hit} and $f\le W+C$. So $\E f(Z')\le f(z)$ for $z\ge z_2$, and $f\to\infty$. By the recurrence criterion~\cite{MT} the watched chain visits $\{z<z_2\}$ infinitely often. From this finite set $0$ is reached in three steps with probability bounded below. So $\tau_0<\infty$ almost surely from every state. Since the chain is not ergodic, it is null recurrent.\qed

\section{Transience: proof of Theorem~\ref{neg}(ii) and Theorem~\ref{pos}(iii)}

\begin{lemma}\label{C}
Let $r>1$ be a real root of $P$ of maximal modulus and multiplicity $\mu$, and let every other root of modulus $r$ have multiplicity at most $\mu$. Put $u_n=(n+3)^{\mu-1}r^n$. Suppose that from $0$, without a return to $0$, the chain can reach states of arbitrarily large size whose direction is as close as we like to that of $(u_0,u_{-1},u_{-2})$. Then it is transient.
\end{lemma}
\begin{proof}
Start from a state close to $N(u_0,u_{-1},u_{-2})$. Put $\eps_k=X_k-l(\mathbf X_{k-1})$. While all arguments are positive, $X_n=Nu_n(1+o(1))+\sum_{k\le n}g_{n-k}\eps_k$, where $g$ solves the linear recursion with $g_0=1$, $g_{-1}=g_{-2}=0$, and $|g_m|\le C(m+1)^{\mu-1}r^m$. A deviation of size $\delta N$ in the start contributes at most $C\delta Nu_n$ for all $n$. With probability tending to $1$ as $N\to\infty$, $|\eps_k|\le(Nu_k)^{0.6}$ for all $k\ge1$ for which the argument $l(\mathbf X_{k-1})+\lambda$ is positive and the previous three counts are at most $2N$ times the corresponding $u$. On this event the noise sum is at most
\[
C(n+1)^{\mu-1}r^nN^{0.6}\sum_{k\ge1}r^{-k}u_k^{0.6},
\]
which is small compared with $Nu_n$. By induction all arguments are positive, and $X_n\ge Nu_n/2$ for all $n$.
\end{proof}

\begin{lemma}\label{T2}
If $b>1$ and $ab+c<0$, the chain is transient \emph{\cite[Proposition~2.4]{C1}}.
\end{lemma}
\begin{proof}
We include the short argument. Choose $0<\eps<b-1$ with $|a|\eps<|ab+c|$. From $(0,z,0)$ with large $z$ the next value $Y\sim\Poi(bz+\lambda)$ satisfies $|Y-bz|\le\eps z$ off an event of probability $e^{-\kappa z}$. Then $aY+cz+\lambda\le(ab+c+|a|\eps)z+\lambda<0$, and the state after two steps is $(0,Y,0)$ with $Y\ge(b-\eps)z$. The failure probabilities are summable along this growth, and $(0,z,0)$ is reached from $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{neg}(ii)]
$P$ has a negative root $-s$.

\emph{$P$ has a real root larger than $1$.} Let $0<r_1\le r_2$ be the other roots, $r_2>1$. If $s>r_2$, then $b=s(r_1+r_2)-r_1r_2>r_2^2>1$ and $ab+c<0$ by~\eqref{id}, and Lemma~\ref{T2} applies. If $s\le r_2$, use Lemma~\ref{C} with $\mu=1$ for $r_1<r_2$ and $\mu=2$ for $r_1=r_2$. It remains to reach the direction. Here $a=r_1+r_2-s>0$. For $\mu=1$ the direction is $(r_2^2,r_2,1)$, and $ar_2+b=r_2^2-c/r_2>0$. So from $0$ one draws a large $N$, then a value close to $r_2N$, whose argument $aN+\lambda$ is positive, and then one close to $r_2^2N$, whose argument is positive too. For $\mu=2$ and $r=r_1=r_2$ we have $a=2r-s$ and $b=2rs-r^2$. The direction is that of $(3,2/r,1/r^2)$, with ratio $2r$ of the second to the third entry, and $2ra+b=3r^2>0$. So the same draws are possible.

\emph{$b>1$, and $P$ has no root larger than $1$.} If $P$ has no positive root, then $ab+c<0$ as in Section~4. Otherwise $0<r_1\le r_2\le1$, and $b>1$ gives $s>(1+r_1r_2)/(r_1+r_2)\ge1\ge r_2$, so $ab+c<0$ by~\eqref{id}. Lemma~\ref{T2} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pos}(iii)]
From $(x,0,0)$ with large $x$ the next value is $ax(1+o(1))$. The next two arguments are $(a^2+b+o(1))x<0$ and $(ab+c+o(1))x<0$, so the next two values are exactly $0$. The state is $(0,0,ax(1+o(1)))$, and the next value is Poisson with mean $acx(1+o(1))$. So the state returns to the axis, multiplied by a factor larger than $1$. With errors $o(1)$ of order $x^{-0.4}$ the failure probability is at most $e^{-x^{0.1}}$ for large $x$, which is summable along the geometric growth. The state $(x,0,0)$ is reached from $0$ in one step.
\end{proof}

\begin{remark}
If $a>0$, $a^2+b<0$, $ab+c<0$ and $ac=1$, the chain is not ergodic for any $\lambda>0$, and it is transient for $\lambda>\frac12$. The proof is that of Section~4 with the steps $Y\sim\Poi(aZ+\lambda)$ and $Z'\sim\Poi(cY+\lambda)$. The increment of $Z$ has mean $(c+1)\lambda$ and variance $(c+1)Z+O(1)$, so $\lambda$ is compared with $\frac12$ again.
\end{remark}

\section{Numerical checks}

Scripts are in the folder \texttt{laif/hawkes-inhibition-memory-three/sim} of \url{https://github.com/ssenge/LAIF}. For $1500$ random triples with $c<0$, without those for which $b$ or the largest real root is within $0.02$ of $1$, the fluid map tends to $0$ from all sampled starts exactly under the condition of Theorem~\ref{neg}(i). Table~\ref{tab} shows a simulation on the boundary $b=1$.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccc}
\toprule
$\lambda$ & $0.1$ & $0.25$ & $0.5$ & $0.75$ & $1$ & $2$\\
\midrule
fraction & $0.12$ & $0.23$ & $0.66$ & $0.96$ & $0.99$ & $1.00$\\
\bottomrule
\end{tabular}
\caption{$(a,b,c)=(3,1,-15)$, start $(0,100,0)$, $500$ runs for each $\lambda$: fraction of the runs in which the sum of the last three counts reaches $3000$ before the chain hits $0$. For $\lambda\le\frac12$ this fraction tends to $0$ as the target $3000$ is replaced by larger and larger numbers.}
\label{tab}
\end{table}

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{C1} M.~Costa, P.~Maillard, A.~Muraro. Stability of discrete-time Hawkes process with inhibition: towards a general condition. arXiv:2409.01660v1, 2024.
\bibitem{C2} M.~Costa, P.~Maillard, A.~Muraro. (Almost) complete characterization of the stability of a discrete-time Hawkes process with inhibition and memory of length two. \emph{Journal of Applied Probability} 61 (2024), 1463--1484. arXiv:2305.08498.
\bibitem{MT} S.~P.~Meyn, R.~L.~Tweedie. \emph{Markov Chains and Stochastic Stability}. Springer, 1993.
\end{thebibliography}
\end{document}